\documentclass[11pt]{amsart}
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsthm,booktabs}
\usepackage[letterpaper,margin=1.13in,headheight=14pt]{geometry}
\usepackage{lmodern,xcolor}
\usepackage[expansion=false]{microtype}
\definecolor{ink}{HTML}{154B62}
\usepackage[colorlinks=true,allcolors=ink,bookmarksnumbered=true]{hyperref}
\usepackage{bookmark}
\usepackage{tikz}
\hypersetup{pdfauthor={Johnny Paglino},pdftitle={A Sharp Universality Threshold for Graded Three-Step Lie Algebras},pdfsubject={Lie algebra laws and singularity types}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{example}[theorem]{Example}
\theoremstyle{remark}

\numberwithin{equation}{section}
\newcommand{\Q}{\mathbb Q}
\newcommand{\C}{\mathbb C}
\newcommand{\PP}{\mathbb P}
\newcommand{\A}{\mathbb A}
\newcommand{\Law}{\mathcal L}
\newcommand{\Rcal}{\mathcal R}
\DeclareMathOperator{\GL}{GL}
\DeclareMathOperator{\Spec}{Spec}

\DeclareMathOperator{\Sym}{Sym}

\title[Universality for graded three-step Lie algebras]{A Sharp Universality Threshold for\\ Graded Three-Step Lie Algebras}
\author{Johnny Paglino}
\urladdr{https://github.com/paglijoh-code}
\date{1 January 2027}
\begin{document}
\begin{abstract}
Fix the dimension $r$ of the last layer of a graded three-step
Lie algebra generated in degree one. We prove that the full schemes
of such laws realize every pointed affine scheme of finite type
over $\mathbb Q$ at a rational point, up to smooth equivalence after
complexification, exactly when $r\ge3$. More precisely, for $r\ge3$ we can take
the first two layers of equal dimension. Given $(X,p)$ as above,
we obtain an isomorphism over $\mathbb Q$ between Zariski open
neighborhoods of a rational law and of $(p,0)$ in $X\times\mathbb A^s$.
The construction transfers collinearities of projective points to
the Jacobi ideal while allowing both brackets to vary. For $r=1,2$
each irreducible component over $\mathbb C$ has unirational reduction. A family of
length-$240$ algebras whose multiplication recovers a plane cubic
turns this global restriction into an obstruction to smooth equivalence.
\end{abstract}
\maketitle

\section{Introduction}

How complicated can the Jacobi identity be near a nilpotent Lie
algebra? Consider, for example, the equations
\[
                         x^2=xy,\qquad y^3=0
\]
at the origin. The support is just the origin, but monic
division in $x$ gives a six-dimensional algebra with basis
$1,y,y^2,x,xy,xy^2$. To realize these equations locally one must
retain the common variable $y$ and the multiplication in this algebra.
Even writing down brackets for which Jacobi gives just these equations
in two parameters would leave a problem. Varying the other structure
constants might remove the singularity entirely.

We study this question for laws on three graded pieces, where
Jacobi is bilinear in two brackets. The dimension of the last piece
counts the scalar components of the identity on a triple of generators.
We show that three components suffice for arbitrary simultaneous
equations. With two components there is a restriction that persists
however large the first two pieces become.

\subsection{The schemes and the threshold}

Let $V,W,Z$ be vector spaces over $\Q$ of positive dimensions $d,w,r$
with fixed bases. Put them in degrees $1,2,3$, respectively. Define
$\Law(d,w,r)$ in the space of pairs
\[
 B\colon\Lambda^2 V\longrightarrow W,\qquad
 C\colon V\otimes W\longrightarrow Z
\]
by imposing all coefficients of
\begin{equation}\label{eq:cyclic}
 C(u,B(v,t))+C(v,B(t,u))+C(t,B(u,v))=0
           \qquad(u,v,t\in V)
\end{equation}
and taking the open where both maps are surjective. Interpret $B,C$
as the brackets on $V,V$ and on $V,W$. Skew symmetry and degree
determine all remaining brackets. Every other homogeneous Jacobi
identity has degree at least four, and the two surjections express
generation by $V$. Thus $\Law$ is the full framed scheme of these
laws. We impose the Jacobi coefficients without taking the
radical of their ideal and take no quotient by changes of basis. We call $r$
the number of outputs. It measures the third layer, which may be
smaller than the center.

Over a field, two pointed schemes of finite type are \emph{smoothly
equivalent} if they are joined by a finite zigzag of smooth morphisms
over the field respecting the indicated points. Points in a zigzag
may be nonclosed. This is the smooth equivalence of singularity types
used in Murphy's law \cite[\S1]{vakil}, here over a fixed field.

\begin{theorem}\label{thm:main}
Fix a positive integer $r$. The following are equivalent.
\begin{enumerate}
\renewcommand{\labelenumi}{\textup{(\roman{enumi})}}
\item $r\ge3$.
\item For every affine finite-type $\Q$-scheme $X$ and $p\in X(\Q)$
there exist $d\ge1$, $s\ge0$ and $\ell\in\Law(d,d,r)(\Q)$
such that there is a pointed isomorphism over $\Q$
\[
 (U,(p,0))\ \simeq\ (U',\ell),\qquad
 U\subset X\times\A^s,\qquad U'\subset\Law(d,d,r)
\]
with both subsets Zariski open.
\item For every such $(X,p)$ there exist $d,w\ge1$ and a point
$\ell$ of $\Law(d,w,r)_{\C}$ for which
$(X_{\C},p)$ and $(\Law(d,w,r)_{\C},\ell)$ are smoothly equivalent
over $\C$.
\end{enumerate}
\end{theorem}

The implication (ii) to (iii) follows by base change and smoothness
of the projection from $U$ to $X$. The dimensions in (ii) depend
on the input. The open isomorphism implies, for example,
\[
 \widehat{\mathcal O}_{\Law(d,d,r),\ell}
       \simeq \widehat{\mathcal O}_{X,p}[[t_1,\ldots,t_s]].
\]
It also controls the birational type of an entire component, a point
to which we return in Section~\ref{sec:consequences}.

\subsection{Why three?}

Choose a basis of $Z$ and view $C$ as $r$ matrices from $W$ to
$V^*$. Consider first matrices which are simultaneously diagonal,
with a scalar on each block. The $r$ scalars on block $i$ form a
column $p_i$ in $Z$. Part of Jacobi now asks for linear relations
among triples of columns. On an open set where a coefficient of a
relation is a unit and the first two columns are independent, the
existence of the relation says exactly that the third point lies
on their projective line. In $\PP^1$ this is automatic. In $\PP^2$
it gives an equation.

The main issue is to make the diagonal calculation valid in the
full law scheme. In Section~\ref{sec:transfer} we choose the internal
bracket of each block so that other Jacobi equations force the
second bracket into this form in moving frames. The exterior algebra
calculation in Lemma~\ref{lem:block} is the key. After elimination,
the only equations left are the collinearities, with their full
minors ideals. The determinant of a variable linear combination of
the matrices recovers the points without their labels.

Section~\ref{sec:config} constructs configurations for which the
collinearities encode the given equations and also recover the
labels. For $r>3$ a planar construction alone would leave the effect
of motion out of the plane unclear. Instead, each operation uses
a plane that can move about a common line. We prove the result for
each $r$ directly.

To see that two outputs fail, we must consider \emph{all} matrix
pencils. In Section~\ref{sec:lower} we use the Kronecker form and
the fact that Jacobi involves just three indices to prove that every
reduced component over $\C$ is unirational. Unirationality by itself gives
little control over a smooth equivalence class. We therefore build
a thickening of a cubic whose generic multiplication determines
two functions on the cubic. The functions descend through smooth
comparisons and force a dominant rational map to the cubic from
a component of any scheme realizing this type.

\subsection{Relation to earlier work}

Nonreduced structure in schemes of Lie laws has long been known.
Carles exhibited nonreduced Jacobi schemes \cite[pp.~60--61]{carles},
in work announced in \cite{carles91}.
Carles and Petit developed reduction and central extension methods
for slices \cite[Theorems~3.1 and~5.3]{cp07} and obtained, for
example, a crossing $uv=0$ \cite[Theorem~5.2]{cp10}. Carles and
M\'arquez \cite[Theorem~2.6]{cm11} obtained slices
$\Spec\C[t]/(t^{p+1})$ for every $p\ge1$ among torus-invariant
nilpotent laws. The laws considered here are metabelian by degree.
For the general graded metabelian moduli problem, Blattner
\cite[Proposition~2.1 and Theorem~2.5]{blattner} discusses the
Koszul presentation and a description by a graded Quot scheme
and a change of frame group.

The configuration argument belongs to the tradition of Mn\"ev's
universality theorem for real configurations \cite{mnev}.
Lafforgue \cite[Theorem~I.14]{lafforgue} gives a scheme-theoretic
form with an open in a product with affine space. See Vakil
\cite{vakil} for the use of incidence schemes in Murphy's law and
Lee and Vakil \cite[Theorem~1.3]{leevakil} for a proof of incidence
universality. The precise precedent for our plane construction is
Cartwright \cite[Theorem~5.3]{cartwright}. For any finite-type
$\mathbb Z$-algebra $R$ he gives a rank-three matroid whose realization
space is an open in $\Spec R\times\A^N$ projecting surjectively to
$\Spec R$. The matroid controls \emph{all} collinear triples. See
also Roy \cite[Theorem~2]{roy} for a smooth comparison using sparse
systems of named incidences.

Representation schemes offer a close comparison. Kapovich and
Millson \cite[Theorems~1.2 and~1.3]{km} relate based projective
arrangements to universality for character varieties of Artin groups.
The Whetstone Math Research Group
\cite[Proposition~1.2 and Theorem~B]{whetstoneA} obtains a threshold
at matrix size three for representations of graph Lie algebras and
right-angled Artin groups. See also \cite[Theorems~1.2 and~1.3]{whetstoneB}
for transverse rigidity and universality with simple targets.
In those problems one chooses a source and varies its representation.
Here the multiplication itself varies, and the fixed integer is the
dimension of its last graded piece.

Other comparisons concern the freedom to choose equations.
Hille \cite[Theorem~1.2]{hille} realizes projective schemes as
quiver Grassmannians for a chosen module, and Ganz
\cite[Corollary~19.3]{ganzQ} uses rank conditions on subspaces
for three chosen alternating forms. A threshold of three also
occurs for affine-linear sections of tensor border rank cones
\cite[Theorem~1.2]{ganz}. A section can be singular even at a smooth
point of its ambient scheme. Our contribution is the passage from
complete collinearity data to an open chart in the full Jacobi
scheme and the matching obstruction for every smaller positive
output dimension. For related local elimination principles see
\cite[Lemmas~2.1 and~2.2]{ganzG}.

\section{Transferring collinearities to Lie brackets}\label{sec:transfer}

We first explain how to make a law remember a configuration. All
constructions in this section are over $\Q$, and $r=\dim Z\ge3$.
We write $\PP(Z)$ for the space of lines in $Z$.

\subsection{Exterior multiplication}

Put $E=V^*$. Regard $B$ as a tensor $\beta\in W\otimes\Lambda^2E$
and $C$ as $A\colon W\to Z\otimes E$, so $A(w)(v)=C(v,w)$.
Jacobi becomes the single vector equation
\begin{equation}\label{eq:jac}
 J_A\beta=0,\qquad
 J_A\colon W\otimes\Lambda^2E\longrightarrow Z\otimes\Lambda^3E,
 \qquad w\otimes\omega\longmapsto A(w)\wedge\omega .
\end{equation}
Indeed, evaluating the exterior product on three vectors gives the
three terms of the cyclic sum. We will use two features of this
formula. First, changing frames by $g\in\GL(E)$ and $h\in\GL(W)$ via
\begin{equation}\label{eq:frames}
 (A,\beta)\longmapsto
 \big((1_Z\otimes g)Ah^{-1},(h\otimes\Lambda^2g)\beta\big)
\end{equation}
multiplies $J_A\beta$ by $1_Z\otimes\Lambda^3g$. Second, suppose
$W=\bigoplus W_i$, $E=\bigoplus E_i$ and $A(W_i)\subset Z\otimes E_i$.
Group the basis tensors on either side of $J_A$ by the multiset of
their three block indices, counting the index on $W$ once and ignoring
$Z$. Then $J_A$ is a direct sum over these multisets. In particular,
if $W_i=E_i$ and $A|_{W_i}=p_i\otimes 1$ for vectors $p_i\in Z$,
the summand for three distinct indices $i,j,k$ is a direct sum of
copies of the matrix
\[
                         [\,p_i\ \ p_j\ \ p_k\,].
\]
For each choice of one basis vector in each block, put the three
coefficients in cyclic order. All signs are then positive. This is
where the incidence geometry of $\PP(Z)$ enters Jacobi.

\subsection{Realization schemes}

Take $n$ labeled, distinct points spanning $\PP(Z)$, with rational
lifts $p_i^0\in Z$. Let $\mathcal T$ consist of \emph{all} unordered
triples of labels collinear at this configuration $P^0$.
In $(\PP(Z))^n$ let $\Rcal(\mathcal T)$ be the locally closed scheme
of distinct spanning points on which each triple in $\mathcal T$
satisfies all $3\times3$ minors and every other triple has rank three.
These conditions are independent of the local lifts. For $r>3$ we
prescribe no further dependencies of four or more points.

\begin{lemma}\label{lem:pivot}
Suppose two columns $p_i,p_j$ over a ring have an invertible
two-row minor. In a basis beginning with these columns the ideal
of maximal minors of $[\,p_i\ \ p_j\ \ p_k\,]$ is generated by the
last $r-2$ entries of $p_k$.
\end{lemma}
\begin{proof}
Adjoin the standard vectors for the other rows to obtain a basis.
Invertible row operations preserve the minors ideal by multilinearity,
and in this basis the assertion follows by expansion.
\end{proof}

Call $\mathcal T$ \emph{asymmetric} if the only permutation of the
$n$ labels preserving $\mathcal T$ is the identity.

\begin{theorem}[Transfer]\label{thm:transfer}
For some $L\ge0$ there is an \'etale morphism
\[
 U\longrightarrow\Law(9n,9n,r),\qquad
 (P^0,0)\in U\subset\Rcal(\mathcal T)\times\A^L
\]
with $U$ open. If $\mathcal T$ is asymmetric, the morphism can be
taken to be an open immersion.
\end{theorem}

Three difficulties separate the direct sum calculation from this
statement. A relation among columns can vanish in a family, the
second bracket can move away from block form, and the law can forget
the labels. We address these by marking a nonzero relation for each
dependent triple, choosing internal brackets that force block form
in moving frames, and recovering the points from a determinant.

\subsection{An exterior multiplication lemma}

We need a block whose internal Jacobi equations distinguish scalar
matrices from all other matrices. In dimension $m>1$, a linear
map from endomorphisms to exterior cubes with scalar kernel requires
$m^2-1\le\binom m3$. The first possibility is $m=9$. We attain it
by using a finite affine plane to index a basis.

\begin{lemma}\label{lem:block}
There is a nine-dimensional rational vector space $N$ with basis
$(e_a)$ and elements $b_a\in\Lambda^2N$ such that
\[
 \Phi\colon\operatorname{End}(N)\longrightarrow\Lambda^3N,\qquad
 X\longmapsto\sum_a Xe_a\wedge b_a,\qquad
 \ker\Phi=\Q\,1_N .
\]
For every $0\ne e\in N$ the images of the $b_a$ in
$\Lambda^2(N/\Q e)$ are linearly independent.
\end{lemma}

\begin{proof}
Index the basis by $G=\mathbb F_3^2$. For each affine line
$\ell$ in $G$ fix a basis wedge $\omega_\ell$ of its three
vectors. For $a\in\ell$ let $b_{a,\ell}$ be the signed wedge of
the other two with $e_a\wedge b_{a,\ell}=\omega_\ell$. Set
\[
 b_a=\sum_{\ell\ni a} c_{a,\ell}b_{a,\ell},
 \qquad \sum_{a\in\ell}c_{a,\ell}=0\quad\text{for each }\ell .
\]
The coefficients range over a rational affine space and $1_N$
lies in the kernel. Give $e_a$ degree $a$ in $G$. The points on
each line sum to zero, so $b_a$ has degree $-a$. Consequently
the matrices $Xe_a=x_a e_{a+\delta}$ of fixed degree $\delta$
map into the degree-$\delta$ part of $\Lambda^3N$.
It suffices to achieve the required ranks separately in each degree.
Each condition that the rank be at least a given integer is open, and finitely many nonempty opens
in the coefficient space have a common rational point.

For $\delta=0$, the equations are
$\sum_{a\in\ell} c_{a,\ell}x_a=0$. On each of eight different lines
choose coefficients $1,-1,0$ to equate a pair. Number the points
by $i+3j$ for $(i,j)\in\{0,1,2\}^2$. The pairs
\[
 01,\quad03,\quad14,\quad24,\quad37,\quad45,\quad58,\quad67
\]
have respective third points $2,6,7,6,2,3,2,8$ on their lines.
They connect all nine points (Figure~\ref{fig:block}). Thus only constant vectors remain.

For a fixed $\delta\ne0$, retain just one parallel class of lines,
of direction different from $\delta$. On each of its three lines
take coefficients $1,1,-2$, and set all others to zero.
Now $x_a$ occurs in a single wedge, supported on
\[
               (\ell\setminus\{a\})\cup\{a+\delta\},
\]
where $\ell$ is the retained line through $a$. These nine triples
are distinct. Two members identify the unique line of the chosen
class containing a pair, and its missing point is $a$. This proves
injectivity in degree $\delta$ and finishes the simultaneous rank
argument.

Finally, a relation among the projected bivectors would give
$\sum_a t_a b_a\in e\wedge N$. Then $Xe_a=t_a e$ defines a matrix
of rank at most one in the kernel, hence the zero matrix.
\end{proof}

\begin{figure}[t]
\centering
\begin{tikzpicture}[x=1.12cm,y=.9cm,font=\small]
\begin{scope}
\foreach \i in {0,1,2} \foreach \j in {0,1,2}{
 \pgfmathtruncatemacro{\k}{\i+3*\j}
 \coordinate (P\k) at (\i,\j);}
\foreach \i/\j in {0/1,0/3,1/4,2/4,3/7,4/5,5/8,6/7}
 \draw[ink,thick] (P\i)--(P\j);
\foreach \k in {0,...,8} \node[fill=white,inner sep=1.2pt] at (P\k) {$\k$};
\node at (1,-.64) {Degree zero};
\end{scope}
\begin{scope}[shift={(6,0)}]
\foreach \i in {0,1,2}{
 \draw[gray,dashed] (\i,-.25)--(\i,2.25);
 \foreach \j in {0,1,2} \fill[gray] (\i,\j) circle (1.6pt);}
\draw[ink,thick] (0,0)--(0,2);
\draw[ink,thick,->] (.12,1)--(.87,1);
\fill[white] (0,1) circle (3pt);
\draw[ink] (0,1) circle (2.5pt) node[left=3pt] {$a$};
\foreach \i/\j in {0/0,0/2,1/1} \fill[ink] (\i,\j) circle (2.5pt);
\node[above,fill=white,inner sep=2pt,yshift=2pt] at (1,1) {$a+\delta$};
\node at (1,-.64) {Nonzero degree};
\end{scope}
\end{tikzpicture}
\caption{The two specializations in Lemma~\ref{lem:block}. Left,
edges indicate equalities, with one pair per selected affine line.
Right, shifting one index out of a vertical line gives a triple
from which the missing index can be read.}
\label{fig:block}
\end{figure}

\subsection{The marked law}

For each label $i$ take copies $E_i,W_i$ of $N$ with corresponding
bases $e_{ia},w_{ia}$. Use their direct sums for $E,W$. Let $b_{ia}$
denote the copy of $b_a$ in $\Lambda^2 E_i$. Choose a functional
$\alpha_i$ on $Z$ with $\alpha_i(p_i^0)=1$ and use varying columns
$p_i$ with $\alpha_i(p_i)=1$ as projective coordinates. Write
\[
                  A(p)(w_{ia})=p_i\otimes e_{ia}.
\]
At the mark take $A^0=A(p^0)$. For each $\{i,j,k\}\in\mathcal T$,
$i<j<k$, choose a nonzero rational relation
$\lambda_i p_i^0+\lambda_j p_j^0+\lambda_k p_k^0=0$, with the
coefficients local to this triple. All three coefficients are nonzero
since any pair is independent. Take
\begin{equation}\label{eq:beta}
 \beta^0=\sum_{i,a}w_{ia}\otimes b_{ia}
 +\sum_{\{i,j,k\}\in\mathcal T}
 \ \sum_{\mathrm{cyc}(i,j,k)}
 \lambda_i w_{i0}\otimes(e_{j0}\wedge e_{k0}).
\end{equation}
Here $0$ denotes one distinguished basis index in each copy.
The first sum satisfies Jacobi by $\Phi(1_N)=0$. Each cyclic sum
gives the chosen relation tensored with
$e_{i0}\wedge e_{j0}\wedge e_{k0}$. The bracket $B^0$ maps
$\Lambda^2(E_i^*)$ onto $W_i$ by independence of the $b_{ia}$,
and $C^0$ is onto since the columns span $Z$. This defines a
rational point of the law scheme.

\subsection{Moving coordinates for the second bracket}

We now work in the ambient affine space of \emph{all} pairs, before
imposing Jacobi. Set $Q_i=\ker\alpha_i$, and for $i\ne j$ fix
$Q_{ji}$ complementary to $\langle p_i^0,p_j^0\rangle$ in $Z$.
Restrict the moving columns to the open on which these complements
still work. In block $ji$ from $W_i$ to $Z\otimes E_j$ write
\begin{equation}\label{eq:slice}
 \begin{aligned}
 \widetilde A_{ii}&=p_i\otimes 1_N+X_i,
       &X_i&\in Q_i\otimes\mathfrak{sl}(N),\\
 \widetilde A_{ji}&=Y_{ji}\quad(j\ne i),
       &Y_{ji}&\in Q_{ji}\otimes\operatorname{End}(N).
 \end{aligned}
\end{equation}
Here $\mathfrak{sl}(N)$ denotes the trace-zero matrices. Denote all
coordinates of $X_i,Y_{ji}$ collectively by $z$.
Take arbitrary $g\in\GL(E)$ and $h\in\GL(W)$ subject only to
$h_{ii}=1_N$ for every $i$. Keep every entry of $\beta$.

\begin{lemma}\label{lem:ambient}
The map obtained by applying \eqref{eq:frames} to
$(\widetilde A,\beta)$ is \'etale near the marked parameters
$(p^0,0,\beta^0,1,1)$. The inverse image of
the law scheme there is given by $J_{\widetilde A}\beta=0$
and the two surjectivity opens.
\end{lemma}

\begin{proof}
Compute the differential to the second bracket at the mark.
In block $ji$, $j\ne i$, the result is
\[
      p_i^0\otimes\dot g_{ji}-p_j^0\otimes\dot h_{ji}
          +\dot Y_{ji}.
\]
The three terms fill complementary summands. In block $ii$ it is
\[
      p_i^0\otimes\dot g_{ii}+\dot p_i\otimes 1_N+\dot X_i.
\]
The last two terms fill the $Q_i$ part uniquely, since matrices
split into scalars and trace-zero matrices over $\Q$.
Thus these differentials are isomorphisms in the indicated variables.
The first bracket has identity derivative in $\beta$ and the second
is independent of $\beta$. The entire Jacobian is invertible, giving
\'etaleness on an open neighborhood. The assertion about equations
follows from the transformation rule for \eqref{eq:jac}.
\end{proof}

\subsection{Eliminating the transverse coordinates}

Let $I$ be the ideal generated by the entries of
$J_{\widetilde A}\beta$ on the ambient parameter space. We work
locally near the marked point, shrinking by nonvanishing of minors.
The parameters $p_i$ still vary independently.

\begin{lemma}\label{lem:transverse}
The ideal $I$ contains every coordinate in $z$. In particular
\[
               I=(z)+(\text{entries of }J_{A(p)}\beta).
\]
\end{lemma}

\begin{proof}
Project some of the Jacobi rows as follows. We write $iii$ and $jii$
for the components of the \emph{target} indexed by those multisets.
The two projections in the $Z$ factor use the moving columns.
\begin{align*}
 iii:\quad& Z\otimes\Lambda^3 E_i
   \longrightarrow (Z/\langle p_i\rangle)\otimes\Lambda^3 E_i,\\
 jii:\quad& Z\otimes E_j\otimes\Lambda^2 E_i
   \longrightarrow (Z/\langle p_i,p_j\rangle)\otimes E_j
           \otimes\Lambda^2(E_i/\langle e_{i0}\rangle)
              \quad(j\ne i).
\end{align*}
Identify the output quotients with $Q_i,Q_{ji}$ by the chosen
complements. All these operations are regular since the corresponding
basis minors are units. At $z=0$ the block decomposition of
$J_{A(p)}$ shows that \emph{every} projected row vanishes identically
for arbitrary $p,\beta$. In fact the Jacobi expression is affine
linear in $z$, so the projected equations are exactly
\[
                         M(p,\beta)z=0 .
\]
We show that $M(p^0,\beta^0)$ is injective.

In $iii$ the only contributing terms of \eqref{eq:beta} have two
exterior indices $i$. These are precisely the internal terms with
$W$ index $i$, so the map on $X_i$ is $1_{Q_i}\otimes\Phi$.
It is injective on the stated domain by Lemma~\ref{lem:block} and
the trace-zero condition.

In $jii$ a term of a cyclic sum in \eqref{eq:beta} could contribute
if its two exterior indices were $i,j$ and a variation of the
second bracket supplied a new $i$. Such a term still contains
$e_{i0}$ and dies in the last quotient. This is the reason for
that quotient. The only surviving terms are internal to block $i$,
with $Y_{ji}$ supplying the index $j$. In each direction of $Q_{ji}$
the map on the corresponding matrix $Y$ is
\[
              Y\longmapsto \sum_a Ye_{ia}\otimes\overline b_{ia}
            \ \in E_j\otimes\Lambda^2(E_i/\langle e_{i0}\rangle),
\]
where $Y$ acts between the identified copies of $N$. This map is
injective by the last assertion of Lemma~\ref{lem:block}.

Together the tests give an invertible maximal column minor at the
mark. Inverting it gives a left inverse to $M$ over the localized
ambient ring. As $Mz$ has entries in $I$, so does $z$. Substituting
$z=0$ gives the ideal equality.
\end{proof}

The identical vanishing before any incidence is imposed matters
here. Injectivity of a linearization in $z$ alone could leave
equations solving for $z$ as nonzero functions of other variables.

\subsection{The residual ideal}

\begin{lemma}\label{lem:residual}
Near the mark, the inverse image of the full law
scheme in Lemma~\ref{lem:ambient} is isomorphic to an open subset of
$\Rcal(\mathcal T)\times\A^L$ for some $L$.
\end{lemma}

\begin{proof}
By Lemma~\ref{lem:transverse} we may set $z=0$. The frame variables
are free up to open conditions. We eliminate entries of $\beta$
over the ring of the moving points, using the direct sum description
of $J_{A(p)}$.

\smallskip
\noindent\emph{One label.}
The $iii$ block is the fixed wedge map
$N\otimes\Lambda^2 N\to\Lambda^3 N$ followed by tensoring with
$p_i$. The wedge map is onto by inspection of basis wedges and
$\alpha_i(p_i)=1$. Hence its kernel gives free variables.

\smallskip
\noindent\emph{Two labels.}
In $jii$ the part $W_j\otimes\Lambda^2 E_i$ maps isomorphically
onto the copy of $E_j\otimes\Lambda^2 E_i$ along $p_j$.
Along $p_i$ the part $W_i\otimes(E_i\wedge E_j)$ gives the
alternation of the two $i$ factors, up to sign. The columns split
off independently, so the first part vanishes and the second leaves
the free kernel $\Sym^2 E_i\otimes E_j$.

\smallskip
\noindent\emph{Three labels.}
For $i<j<k$ each choice of basis indices $a,b,c$ gives a separate
equation
\begin{equation}\label{eq:three}
                   p_i u_{abc}+p_j v_{abc}+p_k t_{abc}=0 .
\end{equation}
The three variables are the coefficients of
$w_{ia}\otimes(e_{jb}\wedge e_{kc})$ and its cyclic permutations.
If the triple is independent at the mark, a unit minor eliminates
all three. Otherwise, in a basis beginning with $p_i,p_j$ write
$p_k$ with coordinates $(s_1,s_2,\rho_1,\ldots,\rho_{r-2})$.
We obtain
\[
 u_{abc}=-s_1t_{abc},\qquad v_{abc}=-s_2t_{abc},\qquad
             \rho_\nu t_{abc}=0\quad(1\le\nu\le r-2).
\]
By \eqref{eq:beta}, $t_{000}$ takes the value $\lambda_k\ne0$.
On its invertibility open the residual ideal for this triple is
therefore precisely $(\rho_1,\ldots,\rho_{r-2})$, the minors ideal
of Lemma~\ref{lem:pivot}. All the $t_{abc}$ are free up to opens.

Different multisets use disjoint coefficient variables, while
each $p_i$ is the same column in every occurrence. Thus these
eliminations give the \emph{sum} of the required ideals in a single
point ring, even when the incidences imply relations among one
another. The nonvanishing conditions, including both surjectivities,
restrict the resulting product to an open containing the mark.
\end{proof}

\subsection{Recovering the labels and the frames}

\begin{proof}[Proof of Theorem~\ref{thm:transfer}]
Base change of the ambient \'etale map in Lemma~\ref{lem:ambient}
to the law scheme gives an \'etale morphism on the inverse image.
Apply Lemma~\ref{lem:residual} and translate the free coordinates
by their rational values at the mark. This proves the first assertion.

Suppose $\mathcal T$ is asymmetric. We check injectivity over every
algebraically closed extension of $\Q$. Contracting the second
bracket of an image law by a variable $\theta\in Z^*$ gives a square
matrix $W\to E$ with determinant
\[
                 \frac{\det g}{\det h}\prod_{i=1}^n\theta(p_i)^9 .
\]
Unique factorization recovers the unordered set of projective points.
If two parameters give the same law, the resulting matching preserves
$\mathcal T$, since every triple outside it has rank three on our
open. Asymmetry gives the order and the normalizations give identical
columns $p_i$.

For the two pairs of frames put $G=g_2^{-1}g_1$ and $H=h_2^{-1}h_1$.
Equality of the second brackets gives
\[
 (1_Z\otimes G)A(p)=A(p)H,\qquad
                p_i\otimes G_{ji}=p_j\otimes H_{ji}.
\]
Pairwise independence kills the off-diagonal blocks. The diagonal
blocks agree, and $h_1=h_2H$ forces $H_{ii}=1_N$ since both $h$'s
have identity diagonal blocks. Thus both ratios are identities.
Undoing the frames in the first bracket recovers $\beta$ and hence
all the parameters.

Finally, the diagonal of an \'etale morphism is an open immersion.
Here it is surjective by the geometric point test, hence an
isomorphism. The morphism to its open image is surjective \'etale
and becomes an isomorphism after base change by itself, by this
diagonal identity. It is therefore an isomorphism by faithfully flat
descent (equivalently, the local inverses glue in the \'etale
topology). This last step uses \'etaleness on the full schemes,
so the argument applies also in the presence of nilpotents.
\end{proof}

\section{Arithmetic on one projective line}\label{sec:config}

A feature of Theorem~\ref{thm:transfer} is that we must control
\emph{every} collinear triple, even on a line used only incidentally.
For instance, if two scalar variables have the same value at the
marked point, identifying their points on a line could destroy an
infinitesimal deformation that separates them.

\begin{proposition}\label{prop:config}
Let $\dim Z=r\ge 3$. For any affine scheme $X$ of finite type over
$\Q$ and $p\in X(\Q)$ there is a configuration of distinct rational
points spanning $\PP(Z)$ with the following properties.
Only the identity permutation of the points preserves the set
$\mathcal T$ of collinear triples. A Zariski neighborhood of the configuration in
$\Rcal(\mathcal T)$ is isomorphic over $\Q$ to a neighborhood of
$(p,0)$ in $X\times\A^m$ for some $m$, with the indicated points
corresponding.
\end{proposition}

For the universality of plane configurations with complete collinearity
data, see Cartwright's scheme-theoretic version of Mn\"ev universality
\cite[Theorem~5.3]{cartwright}, stated modulo the projective frame.
We give a self-contained construction. A single line carries all the
scalars. Each arithmetic operation takes place in a plane through
this line. For $r>3$ we must allow these planes to move independently
over the line even when they coincide at the mark. Finally we make the ordering intrinsic to the triple
system.

\subsection{Separating the scalar values}
Choose a presentation of $X$ by coordinates $x_i$ and relations
\[
 x_i+x_j=x_k,\qquad x_i x_j=x_k,\qquad x_i=x_j,\qquad
 x_i=0,\qquad x_i=1,
\]
allowing repeated indices and the right-hand side $0$ also in
the first two relations. Indeed, clear denominators and equate two
polynomials with nonnegative integral coefficients for each equation.
Compute both sides using $0,1$, addition and multiplication, adjoining
each intermediate value by an equation monic and linear in the new
variable. This gives an isomorphic scheme by substitution. Allow also
$0=0$ so that there is at least one relation.

We now replace these relations by additions and multiplications on
a larger set of scalar labels. We seek a rational lift of $p$ at which
all labels other than the constants are distinct and greater than one.
Repeated uses of one label are allowed.

First write $x_i=u_i-v_i-w_i$, with $v_i,w_i$ free, and put a label
on each $u_i,v_i,w_i$. Expand each relation and move the negative
terms to the opposite side. Use one multiplication and one product
label for each distinct unordered pair occurring as a product, including
squares. Each side is now a list of terms drawn from the labels and
$1$, with repetitions allowed. For instance $x^2=0$ gives
\[
 u^2+v^2+w^2+vw+vw=uv+uv+uw+uw .
\]
At $p$ the leading linear parts $v_i+w_i,v_i,w_i$ of the coordinate
labels are pairwise nonproportional in the independent variables
$v_i,w_i$. Hence distinct product labels have distinct leading
quadratics by unique factorization. All unwanted equalities so far
lie on finitely many proper hypersurfaces. Rational choices avoiding
them exist in the nonempty real open where all coordinate labels
exceed one.

For each relation introduce three more free labels $\tau,\sigma,\xi$
used only for this relation. Starting twice at $\tau$, add successive
terms in the orders
\[
 (\sigma,\ \text{left list},\ \xi)
 \qquad\text{and}\qquad
 (\xi,\ \text{right list},\ \sigma).
\]
Give each partial sum a new label, using \emph{one common label}
for the two final sums. Before the last step the sums in the two
lists have different coefficient vectors in the three free labels.
The last sum involves all three, and each earlier sum uses two.
Within either list, sums with the same vector strictly increase at
the mark. This also treats an empty list. Thus a further generic
rational choice of the free labels greater than one separates all
labels simultaneously, except precisely the intended identification.

Eliminating the shared label by its first definition leaves the
difference of the two original sides after substitution. In particular
the example above imposes $(u-v-w)^2=0$ with its full multiplicity.
Eliminating all products and intermediate sums therefore gives $X$
times an affine space with coordinates $v_i,w_i$ and the triples
$\tau,\sigma,\xi$. The inequalities were used only to select a
rational point. All the auxiliary coordinates remain free.

\begin{example}[A double point]\label{ex:double}
For $x^2=0$ there is also a short direct choice of separated
labels. Put $a=x+2$ and take a free $t$, marked at $10$. Compute
$a^2+4+t$ and $t+4a$ by the two paths below. Numbers at the vertices
are \emph{values at the mark}. Each vertex is a separate variable
except for the common endpoint.
\[
\begin{tikzpicture}[x=1.48cm,y=1.1cm,font=\small,
  value/.style={circle,draw=ink,inner sep=1pt,minimum size=6.3mm},
  patharrow/.style={->,>=stealth,semithick},
  op/.style={font=\footnotesize,inner sep=1pt}]
 \foreach \i/\k in {0/2,1/4,2/5,3/6,4/7,5/8}
   \node[value] (A\i) at (\i,1) {$\k$};
 \foreach \i/\k in {2/10,3/12,4/14,5/16}
   \node[value] (B\i) at (\i,0) {$\k$};
 \node[value,thick] (endpt) at (6.3,.5) {$18$};
 \draw[patharrow] (A0)--node[op,above] {$\times a$} (A1);
 \foreach \i/\j in {1/2,2/3,3/4,4/5}
   \draw[patharrow] (A\i)--node[op,above] {$+1$} (A\j);
 \foreach \i/\j in {2/3,3/4,4/5}
   \draw[patharrow] (B\i)--node[op,below] {$+a$} (B\j);
 \draw[patharrow] (A5)--node[op,above] {$+t$} (endpt);
 \draw[patharrow] (B5)--node[op,below] {$+a$} (endpt);
 \node[left] at (A0.west) {$a$};
 \node[left] at (B2.west) {$t$};
\end{tikzpicture}
\]
After eliminating the other labels, the common endpoint gives
$a^2+4+t-(t+4a)=(a-2)^2=0$. All the displayed values are distinct.
In particular a repeated input in the multiplication causes no
identification between different vertices.
\end{example}

\subsection{Points and directions}
Take an auxiliary vector space with basis consisting of $e,f$ and
one vector $g_i$ per operation. Put
\[
 H=[e],\qquad P_a=[f+ae],\qquad O=P_0,\qquad I=P_1 .
\]
Take $P_a$ for each scalar label, evaluated at the chosen lift of $p$.
In the plane for an operation with corresponding basis vector $g=g_i$, write
\[
 (q,s)=[g+qe+sf].
\]
The line through two such points meets the scalar line at $P_a$
if $\Delta q=a\Delta s$, and at $H$ if $\Delta s=0$.
Call these directions $a$ and $\infty$, respectively.
For each operation add its own points from the corresponding row
of the following array (Figure~\ref{fig:directions}).
\[
\begin{array}{c|ccccc}
 & U&S&T&J&K\\ \hline
 c=a+b &(0,0)&(0,1)&(a,1)&(-b,0)&\text{---}\\
 c=ab  &(0,0)&(0,1)&(0,1/a)&(-1,0)&(-b,0)
\end{array}
\]
The inputs are positive, and in the second row both exceed one.
Thus the points in each row are distinct, also when $a=b$.

\begin{figure}[tb]
\centering
\begin{tikzpicture}[font=\small,line cap=round,line join=round,
  dir/.style={font=\footnotesize,inner sep=1.4pt,fill=white},
  result/.style={line width=1.15pt,ink}]
  \begin{scope}
    \coordinate (U) at (0,0);
    \coordinate (S) at (0,2.45);
    \coordinate (T) at (2,2.45);
    \coordinate (J) at (-2.5,0);
    \draw (J)--(U)--(S)--(T);
    \draw (J)--node[dir,pos=.58] {$b$} (S);
    \draw (U)--node[dir,pos=.42] {$a$} (T);
    \draw[result] (J)--node[dir,pos=.69] {$c$} (T);
    \foreach \pt/\pos in {J/below,U/below,S/above,T/above}
      \fill (\pt) circle (1.55pt) node[\pos] {$\pt$};
    \node at (-.25,-.93) {$c=a+b$};
  \end{scope}
  \begin{scope}[xshift=7.8cm]
    \coordinate (U) at (0,0);
    \coordinate (S) at (0,2.45);
    \coordinate (T) at (0,1.225);
    \coordinate (J) at (-1.68,0);
    \coordinate (K) at (-4.2,0);
    \draw (K)--(U)--(S);
    \draw (J)--node[dir,pos=.70] {$1$} (S);
    \draw (K)--node[dir,pos=.43] {$b$} (S);
    \draw (J)--node[dir,pos=.42] {$a$} (T);
    \draw[result] (K)--node[dir,pos=.44] {$c$} (T);
    \foreach \pt/\pos in {K/below,J/below,U/below,S/above,T/right}
      \fill (\pt) circle (1.55pt) node[\pos] {$\pt$};
    \node at (-2.1,-.93) {$c=ab$};
  \end{scope}
\end{tikzpicture}
\caption{Addition and multiplication with $a=2$, $b=5/2$.
Labels give $\Delta q/\Delta s$ on the common line at infinity
(the two axes are scaled separately), with
horizontal direction $\infty$ and vertical direction $0$.
The heavy segment determines the result.}\label{fig:directions}
\end{figure}

\subsection{All dependent triples}
All triples on the scalar line are dependent. To list the others,
observe first that all pairs of columns are independent. In a
dependence among three points every coefficient must therefore be
nonzero. A basis vector $g$ occurring just once rules this out.
Consequently the points off the line in a dependent triple all come
from one operation, and there are either two or three of them.

For two such points, subtract their columns. Up to scale this is the
only linear combination in $\langle e,f\rangle$. Hence the third
point must be exactly the direction of the pair. Each direction below
occurs once on the scalar line by separation of the labels.
\[
\begin{array}{c|c|l}
 &\text{direction}&\text{pairs}\\ \hline
 \text{addition}&0&US\\
 &\infty&ST,\ UJ\\
 &a,\ b,\ c&UT,\ SJ,\ TJ\quad\text{respectively}\\[2pt]\hline
 \text{multiplication}&0&US,\ UT,\ ST\\
 &\infty&UJ,\ UK,\ JK\\
 &1,\ b,\ a,\ c&SJ,\ SK,\ TJ,\ TK\quad\text{respectively}
\end{array}
\]
These entries follow by taking differences in the array of points.
For example $TK$ in the product has differences $(b,1/a)$.
The list counts pairs separately when directions agree.
For three points off the line, the addition row is split into
two pairs on parallel lines, so none of its triples is collinear.
The multiplication row lies on two axes. A collinear triple must
lie on one of them, as any other line meets their union at most twice.
This gives exactly $UST$ and $UJK$.

Map the formal vector space linearly into a fixed three-dimensional
subspace of $Z$. Preserving any one independent pair or triple is a
nonempty open condition on this map, since the independent columns
can be extended to a basis. The intersection of all these opens has
a rational point. The resulting configuration has precisely the list
above and spans a plane, since $H,O,U$ are independent for any
operation.

\subsection{Recovering the equations in the moving planes}
We verify the local scheme structure in $\PP(Z)$, allowing all
coordinates to vary. For the moment we omit the requirement of
spanning $\PP(Z)$. Work on affine charts around the configuration,
shrinking whenever necessary to invert a minor nonzero at the mark.

Normalize a lift $e$ of $H$ by a fixed linear functional.
By Lemma~\ref{lem:pivot}, the triple $H,O,I$ puts $I$ on the join of
$H,O$. In a lift of $I$ the two coefficients along $e$ and a lift
of $O$ are units. Making the first coefficient one determines a
unique vector $f$ with $O=[f]$, $I=[f+e]$. Conversely $e$ in its
chart and $f$ in $Z$ are free up to opens. The same lemma on triples
through $H,O$ gives each further scalar point the unique form $P_a$,
with one coordinate $a$. All remaining minors on this line now vanish
identically.

In each operation $US$ has direction $0$. Thus $S$ lies on the join
of $U,O$, and normalizing its coefficient along $f$ to one gives
$U=[g]$, $S=[g+f]$ for a uniquely determined vector $g$. Conversely
this vector is free on an open in $Z$. The three columns $e,f,g$
are independent by a unit minor. Every further point of this operation
is required to lie on a join through $U$ and a scalar point (possibly
$H$). This eliminates all coordinates outside $\langle e,f,g\rangle$
by Lemma~\ref{lem:pivot}. Within this plane normalize the coefficient
of $g$ to one. The direction equations on the remaining pairs are
exactly $\Delta q-a\Delta s=0$ or $\Delta s=0$, by taking the
three-column determinant in this basis. All minors in $Z$ generate
this same principal ideal since some three-row minor of the basis
is a unit.

For addition, $UT$ and $ST$ give $q_T=a s_T$ and $s_T=1$.
The directions on $UJ$ and $SJ$ give $s_J=0$ and $q_J=-b$.
The last pair $TJ$ then imposes $a+b-c=0$.
For multiplication, $UT$ forces $q_T=0$, while $UJ$ and $UK$
force $s_J=s_K=0$. The pairs $SJ,SK$ give $q_J=-1$ and $q_K=-b$.
Now $TJ$ gives $a s_T=1$, with $a$ a unit, and $TK$ imposes
$b-c/a=0$. The unused pairs $ST,JK$ and the triples $UST,UJK$
give identities on the two axes.

We have exhausted the list of minors. For $r>3$ no equation identifies
the planes of different operations. The substitutions
and their inverses are regular on opens and involve the same scalar
coordinate at every occurrence of a label. The resulting scheme is
locally an open of the scalar scheme times an affine space, with
$r-1$ parameters for $e$, $r$ for $f$ and $r$ for each $g$.

\subsection{Making the labels recoverable}
Cartwright \cite[proof of Lemma~3.10]{cartwright} adds points until
the original lines have pairwise distinct cardinalities, for use in Galois descent. Here we want to fix even the added points.
Call the points constructed so far the original points.
Each belongs to at least three collinear triples. Indeed, there are
at least four points on the scalar line, and every point off the line
pairs with at least three others in its operation to give distinct
triples. Add $r-3$ spare points represented by a basis of a complement
to the three-dimensional span. They ensure spanning and introduce no
collinear triple. These are open conditions, so each spare point
contributes $r-1$ free parameters.

Let $M$ count the original and spare points together. Take a tree
with three arms of lengths $1,2,M-3$ edges meeting at a center.
The lengths are distinct since even the relation $0=0$ requires
four additions. Label the $M$ edges bijectively by the $M$ points,
placing spares only on edges whose two ends have degree at least
two. There are $M-3$ such edges, enough for all the spares.

Add a new point for each vertex. Choose the center off every join
of two existing points. Proceeding outwards, place each child on the
join of its parent and the edge label. This join contains no third
point already placed. Indeed, by induction every earlier collinear
triple containing a vertex came from an earlier edge, whose label
differs from the current one. Avoid all placed points and all other
joins of placed pairs. This excludes only finitely many points from
the prescribed line, so we can do this over $\Q$. Each step creates
precisely its edge triple. The center varies in a free projective
chart, and Lemma~\ref{lem:pivot} gives one free coordinate per child
on its moving line. This proves the required open product description
after translating the free coordinates to zero at the mark.

Finally count occurrences in triples. Exactly the original points
occur at least four times, since each has gained one triple.
The vertices occur according to their degrees, at most three times,
and the spares once. In each triple avoiding original points, the
only point occurring just once is its spare, by the placement rule.
Thus the triple system identifies the vertices as a set. Two vertices
are adjacent exactly when they occur in a common triple. The center
is unique and the arm lengths are distinct, so every vertex is fixed
by every automorphism. The third point of each edge triple is then
fixed as well. This proves Proposition~\ref{prop:config}.\qed

\begin{proof}[Proof of Theorem~\ref{thm:main}, \textup{(i)} implies \textup{(ii)}]
Apply Proposition~\ref{prop:config} to $(X,p)$ in $\PP(Z)$.
The triple system is asymmetric. Theorem~\ref{thm:transfer}
therefore gives an open immersion from a neighborhood of the
configuration with $L$ additional coordinates. Restrict this
neighborhood over the open of Proposition~\ref{prop:config}.
The result is an open neighborhood of $(p,0)$ in $X\times\A^{m+L}$
isomorphic to an open of $\Law(9n,9n,r)$, where $n$ is the final
number of points. All maps and the image law at the mark are
defined over $\Q$.
\end{proof}

\section{The obstruction in final dimensions one and two}\label{sec:lower}

For two outputs the second bracket is a matrix pencil. Four distinct
eigenvalues of a pencil can have a varying cross-ratio, but each
summand of the Jacobi map involves at most three eigenvalues. This
observation implies unirationality of the components. To
detect the resulting restriction by a \emph{local} comparison, we
construct a family of finite algebras whose multiplication determines
two rational functions on a cubic.

\subsection{Components of the law schemes}

\begin{proposition}\label{prop:unirational}
If $r=1$ or $2$, every irreducible component of
$\Law(d,w,r)_{\C}$ with its reduced structure is unirational.
\end{proposition}

\begin{proof}
We seek a finite collection of families of second brackets $A$,
each over an irreducible rational variety, together covering all
$A$ over $\C$ and with $J_A$ of constant rank on each family. In fact,
the kernels then form vector bundles. All minors above the given
rank vanish on the reduced base, and an invertible minor of that
rank gives a local splitting. Each total space is rational and
irreducible since the bundle is trivial over a dense open. Imposing
both surjectivities cuts out an open, which we discard if empty.
The resulting spaces map to the law scheme by taking $(A,\beta)$.
Their images cover its closed points, since we used the entire
kernel at each $A$. The finitely many irreducible image closures
therefore cover the scheme topologically by density of the closed points. Every component is one of
these closures by maximality, giving the desired domination.

Throughout, independent frame changes on $W,E,Z$ preserve the rank
of $J_A$ by naturality of exterior multiplication. We can include
all such changes in our families by multiplying each base by
$\GL(W)\times\GL(E)\times\GL(Z)$. For $r=1$, the map $A\colon W\to E$
has just one orbit of each possible rank. This gives the required
families in that case.

Now let $r=2$ and write $A$ as a pair $A_0,A_1\colon W\to E$.
By the Kronecker normal form for rectangular pencils
(see \cite[Chapter~XII]{gantmacher} or \cite[\S8.7]{kronecker}), the pair is, up to frame changes, a direct sum
of the following blocks.
\begin{itemize}
\item Multiplication by $X$ and by $Y$ from $\C[X,Y]_{m-1}$
to $\C[X,Y]_m$ in the usual grading, or the transposed pair.
Here $m\ge 0$, with the space of degree $-1$
taken to be zero.
\item A pair $(I,J_m(\lambda))$, where $J_m(\lambda)$ is a single
Jordan block of size $m\ge 1$ and $\lambda\in\C$.
\end{itemize}
The case $m=0$ in the first item accounts for common zero rows and
columns, split off directly by choosing bases adapted to the sum
of the two images and the intersection of the two kernels.
On all regular blocks at once one may make the first arrow invertible
by a common recombination, since only finitely many directions must
be avoided. Normalizing this arrow to the identity and applying Jordan
form to the other gives the second item.

Fix a list of block kinds and sizes, and a partition of the regular
blocks according to equality of their eigenvalues. There are only
finitely many such choices for fixed $d,w$. With $h$ classes, vary
their eigenvalues over the complement of the pairwise diagonals in
$\A^h$, taking a point for $h=0$.

Write $W=\bigoplus_i W_i$ and $E=\bigoplus_i E_i$ according to the
blocks. In $W\otimes\Lambda^2 E$ group the terms by the multiset of
the three indices, counting the index on $W$ once. Use the analogous
decomposition in $Z\otimes\Lambda^3 E$, with repeated indices giving
exterior powers of the same summand. Since each arrow takes $W_i$
into $E_i$, the map $J_A$ respects this decomposition.

Fix one multiset. Its regular blocks involve at most three distinct
eigenvalues. Given any two parameter values, there is a projectivity
of $\PP^1$ carrying each of these eigenvalues to its counterpart,
since ordered triples of distinct points can be normalized to
$\infty,0,1$. Lift this projectivity to a recombination of the two
arrows. On a rectangular block this is just a linear substitution
of binary variables, absorbed by changes of bases in the two spaces
of forms, or by duality for the transpose. On a regular block with
matrix $J=J_m(\lambda)$ the pair becomes
\[
 (aI+bJ,cI+d'J),\qquad f(t)=\frac{c+d't}{a+bt},
\]
where $f$ is the chosen projectivity. The first matrix is invertible
because $f(\lambda)$ is finite. Normalizing it to the identity
leaves $f(J)$. The difference
\[
 f(J)-f(\lambda)I
 =\frac{ad'-bc}{a+b\lambda}(J-\lambda I)(aI+bJ)^{-1}
\]
has the same ranks of powers as $J-\lambda I$, so the Jordan size
is unchanged. These frame changes respect each block index and
intertwine the maps for the chosen multiset. Thus its rank is
constant. Each multiset can use its own projectivity, since the
rank of $J_A$ is the sum of these ranks. This supplies the required
families.
\end{proof}

\subsection{Multiplication at a generic point}

The preceding argument allows nilpotents even at generic points.
These nilpotents will detect the obstruction. For a component
generic point $\eta$ of a finite-type complex scheme $S$, set
\[
 D=\mathcal O_{S,\eta},\qquad
 G(S,\eta)=\bigoplus_{j\ge0}\mathfrak m_D^j/\mathfrak m_D^{j+1}.
\]
Here $D$ is an Artinian local ring of the full scheme and $G(S,\eta)$
is a graded algebra over $\kappa(\eta)$.

\begin{lemma}\label{lem:generic}
Suppose two pointed finite-type complex schemes are smoothly
equivalent. There is a component through each marked point such
that the two generic graded algebras become isomorphic after scalar
extension to a common overfield of the two function fields.
\end{lemma}

\begin{proof}
First consider a smooth morphism $T\to S$ and a component generic
point $\xi$ of $T$. Flatness and going down imply that its image
$\eta$ is a component generic point of $S$. Write $D'=\mathcal O_{T,\xi}$.
Then $D'/\mathfrak m_D D'$ is regular as a local ring of the
smooth fiber and zero-dimensional as a quotient of an Artinian ring.
Hence it is a field and $\mathfrak m_{D'}=\mathfrak m_D D'$.
By flatness, extension of ideals identifies the successive quotients
of powers, compatibly with multiplication. Thus
\[
 G(T,\xi)\simeq G(S,\eta)\otimes_{\kappa(\eta)}\kappa(\xi).
\]

For a zigzag, construct a common pointed source smooth over both
ends. Starting from the first scheme, compose with each forward arrow
and take a fiber product for each backward arrow. There is a point
above the two indicated points in each fiber product, since the
tensor product of two field extensions over a field is nonzero.
This works also for nonclosed marks. Restrict to neighborhoods of the
marks as needed. A component of the common source through its mark
now gives the two components and their common field extension by the
first paragraph.
\end{proof}

\subsection{A thickening of a cubic}

Define
\[
 \Delta=uv(u^2-1)(v^2-1)(u-v),\qquad
 R=\Q[u,v,1/\Delta]/(v^2-u^3+2).
\]
Over this open subset of the cubic take the family
\begin{equation}\label{eq:thickening}
 \begin{aligned}
 F&=yx^2(x-y)^3(x-uy)^4(x-vy)^5,\\
 X&=\Spec\bigl(R[x,y]/(F,(x+y)^{16})\bigr).
 \end{aligned}
\end{equation}
The point $p=(3,5,0,0)$ in coordinates $(u,v,x,y)$ is rational,
since $25=27-2$ and $\Delta(3,5)=-5760$. The five multiplicities
in $F$ distinguish its roots. The second equation makes the fibers
finite while leaving this first relation intrinsic.

Indeed, put $t=x+y$. In $R[t][x]$ we have
\[
 F(x,t-x)=-8(1+u)^4(1+v)^5x^{15}+\text{terms of lower degree in }x.
\]
The leading coefficient is a unit in $R$. Dividing
by this unit gives a monic polynomial over $R[t]/(t^{16})$.
Consequently $X$ is finite free of rank $240$ over $\Spec R$ with
basis $x^it^j$, $0\le i<15$, $0\le j<16$. For the grading in $x,y$
the last degree is $29$, so $(x,y)$ is nilpotent. After base change to $\C$,
the quotient by this ideal is a domain, since $u^3-2$ has simple
zeros and cannot be a square in $\C(u)$. Hence $(X_{\C})_{\mathrm{red}}$ is
the indicated open of the cubic.

\begin{proposition}\label{prop:obstruction}
If a pointed finite-type complex scheme $S$ is smoothly equivalent
to $(X_{\C},p)$, some irreducible component of $S_{\mathrm{red}}$
through the mark admits a dominant rational map to $v^2=u^3-2$.
In particular this component is not unirational.
\end{proposition}

\begin{proof}
Write $K$ for the function field of the complex cubic. At the unique
generic point of $X_{\C}$ the local ring is the algebra
in \eqref{eq:thickening} over $K$. Indeed, after inverting nonzero
elements of the base it is already local with maximal ideal $(x,y)$.
Its associated graded algebra $G$ has the same presentation, since
the powers of this ideal are the degree filtration of an algebra
generated in degree one.

From a commutative graded algebra we extract its degree-one
part and the relations among its products of length $15$,
\[
 H=G_1,\qquad L=\ker\bigl(\Sym^{15} H\longrightarrow G_{15}\bigr).
\]
In our case $H$ has dimension two and $L$ is the line spanned by
$F$, since the other relation has degree $16$. Any generator of
$L$ defines a binary form on $H^*$ with roots on $\PP(H^*)$
distinguished by their multiplicities $1,2,3,4,5$. Normalize the
first three roots in this order to $\infty,0,1$. The other two
then have coordinates $u,v$, as is seen in the coordinate $x/y$.
This ordered pair is independent of a basis of $H$ and of the
generator of $L$.

By Lemma~\ref{lem:generic} there is a component $Y$ of $S_{\mathrm{red}}$
through the mark such that the generic graded algebra of $S$ there
and $G$ agree over a common extension $M$ of $\C(Y)$ and $K$.
The pair of coordinates just recovered descends to $\C(Y)$.
Indeed formation of $H$ and $L$ commutes with extension of fields,
so their dimensions are already two and one over $\C(Y)$. The
multiplicities of the geometric roots are unchanged upon passage
to an algebraic closure of $M$. The absolute Galois group
of $\C(Y)$ therefore fixes each root, as it alone has its
multiplicity. In characteristic zero this makes all five roots
rational over $\C(Y)$. The normalization is defined over this same
field and commutes with extension. We obtain $a,b\in\C(Y)$ with
images $u,v$ in $M$. In particular
\[
 b^2=a^3-2,\qquad a\notin\C,
\]
since $K$ embeds in $M$. This proves dominance.

If $Y$ were unirational, composing with a dominant rational map from
affine space and restricting to a line through two points of
definition with different first coordinates on the cubic would give
rational functions $a,b$ on $\PP^1$ satisfying the same conditions.
Since $a$ is nonconstant in characteristic zero, the differential
$da/b$ is nonzero. Yet it is regular everywhere. At a zero of $b$
use $da/b=2\,db/(3a^2)$, and at a pole the pole orders of $a,b$
are $2k,3k$ for some $k\ge 1$, so $da/b$ has order $k-1$.
This is impossible on $\PP^1$. A regular differential is polynomial
in an affine coordinate and so must vanish if it has no pole at
infinity.
\end{proof}

Propositions~\ref{prop:unirational} and~\ref{prop:obstruction}
exclude the same pointed scheme for all $d,w$ when $r=1$ or $2$.
This proves the remaining implication of Theorem~\ref{thm:main}.

\section{Consequences and questions}\label{sec:consequences}

\begin{corollary}\label{cor:components}
Let $X$ be an affine variety over $\Q$ with a rational point and
suppose $X$ is geometrically integral. For each $r\ge3$ there
are $d,s$ such that a reduced irreducible component of
$\Law(d,d,r)$ is birational over $\Q$ to $X\times\A^s$.
The same conclusion holds after extension to $\C$.
\end{corollary}

\begin{proof}
The open on the product side in Theorem~\ref{thm:main}(ii) is
irreducible and dense. Its image is an irreducible open, hence
dense in an irreducible component. This argument works over both
fields.
\end{proof}

For example, apply the corollary to the open cubic $\Spec R$ of
Section~\ref{sec:lower}. Already the reduced curve gives components
that are not unirational for every $r\ge3$. To exclude smooth
equivalence for $r\le2$, the reduced curve alone would be useless,
since it is smooth. The thickening \eqref{eq:thickening} makes the
curve visible to a local invariant.

The same open chart also realizes any finite local $\Q$-algebra
$D$ with residue field $\Q$ as the transverse algebra along a
smooth reduced open. Indeed take $X=\Spec D$. On the product side
the reduction is an open in $\A^s$. At its generic point the
local ring of the full scheme is $D\otimes_{\Q}\Q(t_1,\ldots,t_s)$.
For the example in the introduction this gives the six-dimensional
algebra over that function field, with $x^2=xy$ and $xy^2\ne0$.
Thus even products of generic nilpotents can be prescribed.

Two questions delimit the scope of the result.
\begin{enumerate}
\item Which finite local $\Q$-algebras with residue field $\Q$ occur
up to smooth equivalence after complexification with two outputs?
The obstruction above uses a family of such algebras. For a single
algebra the recovered root coordinates would be constant.
\item What happens upon forgetting the grading and allowing all
deformations among Lie laws of nilpotency class at most three?
The proof of Lemma~\ref{lem:transverse} uses the prescribed degrees
to identify every surviving term. Extra brackets in a larger
deformation space require a separate analysis.
\end{enumerate}

\bigskip

\emph{Use of AI.} The results were discovered with AI research tools directed by the author. The text of this paper was written mainly by AI tools. AI systems also searched the literature and checked the proofs, and the changes they asked for were made.

\emph{Reading.} The author has read the abstract and the introduction, and relies on checks by AI systems for the rest. No person has checked the proofs line by line. There has been no peer review by a journal.

\emph{Formal proof.} The results of this paper have not been formalized.

\begingroup
\raggedright
\providecommand{\bysame}{\leavevmode\hbox to3em{\hrulefill}\thinspace}
\providecommand{\MR}{\relax\ifhmode\unskip\space\fi MR }
% \MRhref is called by the amsart/book/proc definition of \MR.
\providecommand{\MRhref}[2]{%
  \href{http://www.ams.org/mathscinet-getitem?mr=#1}{#2}
}
\providecommand{\href}[2]{#2}

\endgroup
\end{document}